\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Method bases and genuine cooperation}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Method Bases and Genuine Cooperation in Polynomial Calculus},
  pdfkeywords={proof complexity, polynomial calculus, clause exchange, finite fields, case analysis, method bases, decision trees}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\I}{C_{\mathrm{int}}}
\newcommand{\Cse}{C_{\mathrm{case}}}
\newcommand{\hl}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\Nat}{C_{\mathrm{ind}}}
\newcommand{\Hyb}{C_{\mathrm{hyb}}}
\newcommand{\Primes}{\mathcal P}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Bmin}{\mathcal B}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cA}{\mathcal A}
\newcommand{\cT}{\mathcal T}
\newcommand{\bset}{\{0,1\}}
\begin{document}
\title{Method Bases and Genuine Cooperation\\[2pt]
in Polynomial Calculus}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
When can a choice of proof method after some queries replace the
exchange of intermediate conclusions? Fix finitely many prime fields
for polynomial calculus with resolution. For each subset of fields,
we ask whether a family of unsatisfiable CNFs has polynomial-cost
refutations by certified clause exchange, and whether it has such
refutations by decision trees with a single field chosen at each leaf.
We characterize the two feasibility laws jointly. Both must be monotone
and vanish at the empty set. Case feasibility implies exchange feasibility,
and the laws agree on singletons. Every such pair is realized by a
linear-size family of bounded width and bounded variable occurrence.
On this family one simultaneous batch suffices whenever exchange succeeds,
and all negative cases have exponential cost. Where exchange succeeds
but case analysis fails, every polynomial-cost hybrid proof has a path
with linearly many distinct messages that can be matched to distinct
input bits they mention. This holds without a message width bound.
\end{abstract}

\noindent\textbf{Keywords.} Polynomial calculus, proof complexity, finite fields,
case analysis, clause exchange.

\noindent\textbf{2020 Mathematics Subject Classification.} 03F20, 03F07, 68Q17.

\section{Which methods have to cooperate?}

Two algebraic methods together may give a short refutation for different
reasons. A few input bits might reveal which method to use. Or one
method might have to establish facts that the other uses. How much
freedom is there to prescribe which explanation applies to each subset
of a fixed collection of methods?

Let $\Primes$ be a fixed nonempty finite set of primes. Method $p$ is
polynomial calculus with resolution (PCR) over $\F_p$.
Consider a family $(F_n)$ of unsatisfiable formulas in conjunctive normal
form (CNF) of length polynomial in $n$. A proof family is \emph{short}
if its cost is polynomial in $n$. For $S\subseteq\Primes$, let
$f(S)$ and $g(S)$ be the indicators of the following two properties.
\begin{itemize}[leftmargin=1.55em]
\item \textbf{Exchange.} There are short proofs in which methods from $S$
certify clauses on input bits for reuse, ending with a
refutation in one available field.
\item \textbf{Case analysis.} There are short decision trees querying input
bits. Each leaf chooses a method from $S$ to refute the restricted
formula. No clauses are exchanged.
\end{itemize}
Both rules allow all input bits, including bits used to encode field
elements. All local proofs contribute to the cost. Section~\ref{sec:model}
specifies the rules, including a hybrid that permits both operations.
Values at the empty set are zero by convention.

Write $\Bmin(u)$ for the antichain of minimal true sets of a monotone
law $u$. These are its \emph{method bases}. Define
\[
 i_f(S)=\max_{p\in S} f(\{p\}),\qquad \max\varnothing=0.
\]
Thus $i_f(S)=1$ means that some fixed method in $S$ suffices for the family.
We call $f(S)=1$, $g(S)=0$ \emph{genuine cooperation} on $S$.

\begin{theorem}[Joint realization]\label{thm:main}
Two functions $f,g:2^\Primes\to\bset$ occur as the exchange and case laws
of a common CNF family if and only if they are monotone and
\begin{equation}\label{eq:laws}
 f(\varnothing)=g(\varnothing)=0,\qquad i_f\le g\le f .
\end{equation}
The realizing family can be chosen with $\Theta(n)$ variables, clauses
and literal occurrences, with both clause width and occurrences per
variable bounded by constants. For every nonempty $S$ the following
table gives its short-proof indicators. A native proof uses one field
for the entire instance. A hybrid proof allows both queries and exchange.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Rule & Native & Case analysis & Exchange & Hybrid\\
\midrule
Indicator & $i_f(S)$ & $g(S)$ & $f(S)$ & $f(S)$\\
\bottomrule
\end{tabular}
\end{center}
Every false entry in this table has cost at least $2^{cn}$ for some $c>0$
and all sufficiently large $n$. Every true entry has a proof of cost
$O(n^2\log(2+n))$ with constant PCR degree. The positive case proofs
have constant query depth. The positive exchange proofs use at most one
simultaneous batch of bounded-width clauses with $O(n)$ literal
occurrences in total.

There are constants $a,b>0$ such that for all sufficiently large $n$
and every nonempty $S$ with $g(S)=0$, each hybrid proof of cost below
$2^{bn}$ has a root-to-leaf path containing $k\ge an$ distinct nonfinal
messages $C_1,\ldots,C_k$ that can be matched to pairwise distinct bits
$x_1,\ldots,x_k$ with $x_i$ occurring in $C_i$. This holds without
a message width bound.
\end{theorem}

Here and below all constants may depend on the fixed list and the two
laws. No uniform algorithm for finding the formulas or proofs is assumed.
For monotone laws vanishing at the empty set, $i_f\le g\le f$ means
exactly that $g\le f$ with equality on singletons. Only the classification
is asserted for general families. The cost gaps and path bound refer to
the particular realizing families.

On the realizing families, genuine cooperation has a sharp linear cost in the
number of distinct clauses, the number of distinct bits in messages
and the total number of literal occurrences in messages. A single wide
clause could cover every bit. The path bound rules out such a shortcut
even if the proof also branches.

\begin{example}[Three methods]\label{ex:three}
Take $\Primes=\{2,3,5\}$, let $f$ require at least two methods and let
$g$ require all three. Each of the three pairs is a minimal exchange
basis. For the family constructed here every pair needs linearly many distinct messages on some path of
any short hybrid proof.
With all three methods, a constant number of queries suffices without
a single message. No fixed field has a short proof. Thus the need to
communicate can disappear when a method is added.
\end{example}

\hl{Proof idea}
We encode a flow of impossible total charge. Each vertex is assigned to a
prime. The field at that vertex can prove the local flow constraint
by eliminating auxiliary variables from a sparse linear system.
Together the fields can expose the entire flow contradiction. A case
tree faces a different problem. Either the tree already has exponentially many leaves, or we
can follow a path on which the flow can still be completed with a
single violation at a vertex assigned to a prime different from the
leaf field. That leaf is then left with a hard linear system. A second type of block uses explicit
selector bits to allow case analysis. Combining the two types requires
a lower bound stable under disjoint conjunction and under arbitrary
changes of the certifying field.

\subsection*{Relation to existing results}
Polynomial calculus and PCR were introduced in \cite{CEI,ABRW}.
We use characteristic separation and character methods for modular
constraints \cite{BGIP}, boundary expansion \cite{AR,Fil,MN} and
the algebraic view of constraint encodings \cite{AO,CGP}.
Size--degree tradeoffs for individual proofs are classical \cite{IPS}.

\hl{Choosing the characteristic}
A particularly close precedent is the construction of Berkholz and
Grohe \cite{BG}. In the proof of Theorem~6.1 of their full version,
a special charge in $\mathbb Z_2\times\mathbb Z_3$ chooses between
two modular obstructions. A related disjunction occurs in the work
of Lichter and Pago \cite{LP}. Conneryd, Ghannane and Pang
\cite[Section~1.3, footnote~2]{CGP} explain the degree lower bound
over each fixed field by restrictions. Our selector in
Section~\ref{sec:assembly} uses this choice principle. Such a selector
alone is easy for a tree allowed to inspect the choice and then pick
its field. The blocks in Section~\ref{sec:modules} distribute the
possible violation over many vertices, keeping the choice available
to a lower-bound argument even after adaptive queries.

\hl{Choosing a procedure}
Backdoor trees \cite{SS} permit adaptive branching, and heterogeneous
backdoors \cite{GMO} permit different tractable classes under different
assignments. Here each leaf pays for a PCR refutation. Our path argument
is related to tree-like resolution lower bounds \cite{BGL}. The
binomial estimate in Section~\ref{sec:model} is related to classical
rank and size estimates for decision trees \cite{EH,DM}. We bound
copies of each original proof step by counting subsets of bits that
can be matched to its preceding messages.

\hl{Exchanging conclusions}
Cooperating decision procedures \cite{NO} and proof systems for SMT
\cite{RKG} also combine specialized reasoning with shared consequences.
Here every exchange requires a paid certificate over one field, while
its consumer may use another field. Separate lower bounds for all
fixed fields leave this possibility open. Proposition~\ref{prop:lower}
controls the entire transcript, including arbitrary-width messages,
using a local Boolean test shared by the different fields.

\section{Proof rules and simulations}\label{sec:model}

\hl{Local calculus}
Write each line as a polynomial understood to equal zero. For each
Boolean bit $x$, PCR has formal variables $x,\bar x$ and axioms
\[
 x+\bar x-1,\qquad x^2-x,\qquad \bar x^2-\bar x.
\]
For a clause $C$ use the falsity monomial
$P_C=\prod_{\ell\in C}z_\ell$, where $z_x=\bar x$ and $z_{\neg x}=x$.
Clauses are sets, tautologies are discarded, and $P_{\varnothing}=1$.
A derivation can take a linear combination of two earlier lines
(possibly the same line twice) or
multiply one earlier line by one formal variable. A refutation ends
with $1$. Lines can be reused. We charge one plus the number of
monomials in each expanded line, including premises used, and measure
degree by formal total degree.

We will use bounded local calculations over fixed fields. On constantly
many bits any bounded-degree polynomial vanishing on the common Boolean
zeros of given bounded-degree lines can be derived at constant cost and
degree. Indeed, reduce powers using the Boolean axioms, use
$x\bar x=x(x+\bar x-1)-(x^2-x)$, and insert missing factors
$x+\bar x$ by the complement axiom to expand in complete assignment
indicators. For each excluded assignment, multiply a line nonzero there
by its indicator and divide by the nonzero value after reduction. This
derives that indicator. All operations use the displayed rules. The same
argument with all bits proves completeness without the cost bound.

\hl{Global rules}
Fix $S\ne\varnothing$. All certificates use only the unassigned original
bits and their formal complements. All messages are clauses on unassigned
original bits. A \emph{native} refutation uses just one field
from $S$. Its minimum cost, allowing a choice of that field, is $\Nat$.
In a \emph{pure case tree}, each internal node queries an unassigned
original bit and has both answer branches. Each leaf supplies a native
refutation under its path assignment. Charge every node and all leaf proofs, with minimum $\Cse$.

A \emph{message} $C$ requires a native refutation of the current premises
together with the unit clauses setting every literal of $C$ false.
Charge the certificate and $1+|C|$. In a \emph{flat exchange proof} the
premises are the input and all earlier messages. The proof ends by
certifying the empty clause, with minimum total cost $\I$. A batch of
nonfinal messages is simultaneous if each uses only premises available
before that batch. A native proof needs zero batches.

A \emph{hybrid} is a case tree permitting lists of messages at its nodes
before the query or terminal refutation. The premises are the input and
ancestor messages restricted by the path, and earlier messages at the same
node. Nothing can be reused from a sibling branch. Charge all nodes, messages and terminal proofs,
with minimum $\Hyb$. A path sees a message at the node where it is
issued, before any later queries simplify it. The final contradiction
is never counted as a
message for purposes of volume or support. Write
\[
 v=\#\bigcup_C\operatorname{vars}(C),\qquad
 V=\sum_C |C|
\]
over all nonfinal message occurrences in the proof. In particular,
$v\le V$ and $v$ counts a bit just once even across different branches.
A flat proof can be viewed as a one-node hybrid: the final empty clause's
unit publication cost pays for the terminal node. All rules are sound
by induction on the certificates and the query tree.

\begin{lemma}[Restriction]\label{lem:support}
A partial Boolean assignment restricts a proof in any of the four
models to a proof of the restricted input at no greater cost.
\end{lemma}
\begin{proof}
Substitute complementary constants in the two formal variables for each
fixed bit. Drop zero lines, bypass multiplications by one and turn a
linear combination with only one surviving parent into a scalar multiple
using that parent twice. A satisfied clause disappears. False literals
drop out of any remaining clause, and their falsifying units are satisfied.
If a message becomes empty at its issuing node, its restricted certificate
closes the node. Prune any query answered by the restriction, appending
the selected child's list after the current list. An inherited clause
that becomes empty farther down is still available there as a restricted
premise. These operations preserve the stated charges or decrease them.
\end{proof}

\subsection{How many messages can a case tree eliminate?}
For a root-to-leaf path $P$ of the original hybrid proof, let $G_P$ be
the bipartite graph whose left vertices are the \emph{distinct} nonfinal
clauses issued on $P$ and whose right vertices are the distinct bits
occurring in them. Join a clause to each bit it mentions, ignoring the
sign. Denote the number of right vertices by $v_P$ and the largest
matching size by $\nu_P$. Let $\mathcal M_P$ consist of all subsets of
the right side that can be matched to distinct clauses, including the
empty subset. Thus a single message of width $w$ gives $w+1$ such sets,
even if the message occurs many times. With $C=x\vee y\vee z$
and $D=\neg z$, the matchable sets are $\varnothing$, the three
singletons, $\{x,z\}$ and $\{y,z\}$. The set $\{x,y\}$ is missing
because both bits occur only in $C$.

\begin{proposition}[Pathwise simulation]\label{prop:path}
A hybrid or flat proof of cost $s$ satisfies
\begin{equation}\label{eq:support}
 \Cse(F;S)\ \le\ s\max_P|\mathcal M_P|
 \ \le\ s\max_P\sum_{j=0}^{\nu_P}\binom{v_P}{j}
 \ \le\ s\,2^v .
\end{equation}
\end{proposition}
\begin{proof}
\emph{Simulate one occurrence.}
Process the old tree in order, keeping all assignments already made
in the new case tree. Retain an old query if its bit is free and
otherwise go directly to its determined child. At an old terminal
node use its restricted proof.

At a message $C$, first skip it if any literal is already true.
Otherwise query its remaining literals in a fixed order, stopping at
the first true literal. Continue the simulation separately from each
such success. If every literal is false, end this branch with the
restricted certificate for $C$. This includes the case of no remaining
literals. All earlier messages on a continuing branch have a literal
fixed true, so their premises disappear. On the failing branch the
temporary units disappear as well. Lemma~\ref{lem:support} therefore
justifies the new leaf proofs using only the restricted input.

\emph{Count copies of a fixed step.}
Regard an original query, message occurrence or terminal proof with
its node as a step. Fix a step $e$ and extend its unique ancestry to
any original path $P$ through $e$. For each history reaching the
entrance of $e$ in the simulation, record the set $U$ of bits on which
an extra query in an earlier message scan first found a true literal.
Each recorded bit was fresh at that query. A clause that has already
succeeded stays satisfied and is skipped on every repetition. Pairing
each recorded bit with its successful clause therefore gives a matching,
so $U\in\mathcal M_P$.

This set alone determines the history at $e$. Replay its original
ancestry, taking the old query answers from that ancestry, including
any answers forced by prior scans. At a fresh scan query on $x$, make
the queried \emph{literal} true exactly when $x\in U$. Indeed, once a fresh query makes a literal false, its bit
is fixed and cannot be recorded by a later scan. The rule also determines which messages are
skipped and where every scan stops. This proves injectivity even for
negative literals and interleaved old queries.

\emph{Charge the simulation.}
Each copy of a message requires at most $|C|$ query nodes and at most
one failure leaf with its certificate. Its charge fits in the original
$1+|C|$ plus certificate cost. Each copied old query or terminal costs
at most its original charge. Summing the charge of every step times its
number of copies proves the first inequality. The other two follow by
counting sets of size at most $\nu_P$ and using $v_P\le v$.
\end{proof}

\begin{corollary}[Many clauses on one path]\label{cor:path}
Suppose $F_n$ has at most $Kn$ input bits and $\Cse(F_n;S)\ge 2^{cn}$
for constants $K,c>0$. There are $a,b>0$ such that every hybrid proof
of cost $s<2^{bn}$ has an original path $P$ with $\nu_P\ge an$.
\end{corollary}
\begin{proof}
For a path maximizing the binomial sum and any $0<t<1$,
\[
 2^{cn}/s\le \sum_{j=0}^{\nu_P}\binom{v_P}{j}
 \le t^{-\nu_P}(1+t)^{v_P}.
\]
Choose $t$ so that $K\log_2(1+t)<c/3$, and take $b=c/3$.
Then $\nu_P\ge cn/(3\log_2(1/t))$. This argument allows unbounded
message widths and arbitrary interaction between queries and messages.
\end{proof}

\subsection{Comparing the proof rules}

\begin{lemma}[Two simulations]\label{lem:sim}
A hybrid proof flattens to an exchange proof at polynomial cost in
the input length and proof cost. An exchange proof using just one field
converts to a native refutation at polynomial cost. Neither conversion
requires a degree bound.
\end{lemma}
\begin{proof}
Write $m$ for the number of input bits and $s$ for the old cost.
For a path assignment $\rho$ let $G_\rho$ be the disjunction of literals
denying the path decisions. In a depth-first traversal issue
$G_\rho\vee C$ for each local message $C$. The falsifying units now
give the path assignment and the local units. When an input clause or an earlier guarded message on the path
survives, recover its restricted version. This applies also to
messages issued earlier at the current node. To drop a factor $z$ set to one from $zM$,
derive $(z-1)M$ using the path unit and the complement axiom and
subtract. Thus the old local certificate can be replayed once.

At a leaf certify $G_\rho$ the same way. After the two children of
an internal node have closed, their guards reduce under the parent
path units to opposite units. Certify the parent guard by adding
their falsity indicators and using the complement axiom. The root
guard is empty. Guard lengths are at most the original node count.
Each factor removal uses $O(w+1)$ work on a clause of width $w$,
with at most $m$ removals for a used premise. No child proof is
copied. Including the parent guards and charging each used premise
to its old line, the cost is $O((m+1)^2s)$.

For the second simulation retain already derived message monomials.
To derive $P_C$, replay the certificate for $C$ with every line
multiplied by $P_C$. Multiply ordinary premises by its factors in
sequence. A temporary unit has as falsity indicator the formal twin of
a factor of $P_C$, so its guarded line follows from the identity for
$x\bar x$ above by multiplication. Both inference rules commute with
the fixed multiplier. The last line gives $P_C$. Each premise is a clause monomial or a constant-size axiom, so
preparing a guarded premise takes $O(m+1)$ work. A fixed monomial
multiplier preserves term counts and earlier derivations are shared.
The total cost is $O((m+1)s)$.
\end{proof}

The first simulation implies $g\le f$. The second gives agreement on
singletons. Monotonicity is immediate, proving necessity in
Theorem~\ref{thm:main}. For arbitrary families the best individual field
at a given $n$ might vary with $n$. The uniform exponential gaps proved
below exclude this issue for the realizing families.

\section{A sparse system with many distinguishable violations}
\label{sec:carrier}

We need a linear system with two properties. Globally, each of many
specified right-hand-side entries must vanish separately. Locally,
small groups of rows should impose few dependencies, even after some
variables have been fixed. We call the system carrying these entries a
\emph{carrier}.

\begin{lemma}[Sparse matrix]\label{lem:matrix}
There exists $\alpha>0$ such that for all large $n$ a zero-one matrix
$M$ with $N=2n$ rows and $n$ columns has row weight at most eight,
column weight at most sixteen and
\begin{equation}\label{eq:expand}
 |\partial U|\ge |U|\qquad(1\le |U|\le \alpha N),
\end{equation}
where $\partial U$ consists of columns meeting exactly one row of $U$.
For each prime $p$ one can mark $n$ rows $I_p$ so that the coordinate
vectors $e_i$, $i\in I_p$, are independent modulo $\im M$ over $\F_p$.
\end{lemma}
\begin{proof}
Independently eight times, match the rows by a uniform bijection to
$N$ slots, two per column. Keep a single incidence wherever at least
one match occurs. A set of $k$ rows has all its neighbors in a specified
set of $5k$ columns with probability at most $(5k/n)^{8k}$, by sampling
without replacement within each bijection. The probability that any such
row set has at most $5k$ neighbors is at most
\[
 \binom Nk\binom n{5k}(5k/n)^{8k}
 \le [C(k/N)^2]^k
\]
for an absolute constant $C$. Choose $\alpha$ so that $5\alpha<1/2$
and $C\alpha^2<1/4$. Summing for $k\le\alpha N$ gives less than one.
For a successful matrix, if $U$ has $r$ neighbors, at most $8|U|$
incidences meet them, so $|\partial U|\ge 2r-8|U|$. This implies
\eqref{eq:expand}. Finally the cokernel has dimension at least $n$
and is spanned by the images of the coordinate vectors.
\end{proof}

The mark set can depend on the field. For $i\in I_p$ extend the dual
functional on the marked images taking
value one at $i$ and zero at the other marks to the entire cokernel.
Its pullback $\lambda_i$ satisfies
\begin{equation}\label{eq:dual}
 \lambda_i^T M=0,\qquad \lambda_i^T b=b_i
 \quad\text{if }\supp b\subseteq I_p .
\end{equation}
In particular a charge $b$ supported on the marks is consistent with
$Mz=b$ precisely when $b=0$.

\hl{Boolean encoding}
A symbol $z$ in $\F_p$ has indicators $x_{z,a}$, $a\in\F_p$, with
one at-least-one and all pairwise at-most-one clauses. The value of $z$
over its own field is represented by $\sum_a a x_{z,a}$. For each
local relation, exclude each forbidden tuple by the disjunction of
the negations of its selected indicators. An ordinary Boolean parameter
uses just the literal false at its forbidden value. Fixing whole symbols to legal values
deletes clauses for tuples that disagree with the assignment. In every
other clause it deletes the fixed literals. The result is exactly the
encoding of the restricted relation, up to repeated clauses.

In a doubled carrier we encode
\begin{equation}\label{eq:double}
 M(z^+-z^-)=b
\end{equation}
with two independent symbols per column. In applications a marked $b_i$
can itself be a Boolean function of constantly many other symbols or bits,
encoded directly in that row's relation. Use the sum of the corresponding
tuple indicators as a polynomial for this function, taking values in
$\F_p$. No bit for $b_i$ is introduced.

\begin{lemma}[Extracting one entry]\label{lem:extract}
If $b$ is zero off the marks, the PCR method $p$ derives $b_i=0$ for
any specified mark at constant degree and cost $O(n\log(2+n))$,
including the row derivations.
\end{lemma}
\begin{proof}
Derive each row polynomial by the bounded local calculation of
Section~\ref{sec:model}. Take the linear combination with coefficients
$\lambda_i$ in~\eqref{eq:dual}. The two copies cancel separately.
Each initial row has constantly many terms. A balanced binary summation
tree has $O(n)$ terms counted with multiplicity at each level, since
the summands of different nodes on a level are disjoint lists of rows.
Scaling and adding do not increase degree.
\end{proof}

\subsection{What changes under deletion?}
Let $M_J$ denote $M$ with a set $J$ of $j$ columns deleted, retaining
all rows. In the remainder set
\[
 d=\lfloor\alpha N/16\rfloor,\qquad L=\lfloor\alpha N/2\rfloor,
 \qquad j\le d.
\]
Write $\wt$ for support cardinality. Call a charge $b$ \emph{admissible}
for $M_J$ if $h\cdot b=0$ whenever $M_J^Th=0$ and $\wt h\le\alpha N$.
Adding any element of $\im M_J$ preserves admissibility.

\begin{lemma}[Exceptional rows]\label{lem:deletion}
There is a set $D(J)$ of at most $j$ rows, independent of the field,
containing the supports of all the kernel vectors in the definition of
admissibility. In particular, $e_i$ for $i\in I_p\setminus D(J)$ is
admissible but does not belong to $\im M_J$.
\end{lemma}
\begin{proof}
For every $h$ of weight at most $\alpha N$,
\begin{equation}\label{eq:weight}
 \wt(M_J^Th)\ge |\partial(\supp h)\setminus J|\ge \wt h-j.
\end{equation}
Each surviving boundary coordinate has just one nonzero contribution.
Let $D(J)$ be the union of all row sets $U$ of size at most $\alpha N$
with $\partial U\subseteq J$. Each such set has size at most $j$.
A boundary column of a union is a boundary column of a member, so
a first partial union exceeding $j$ would have size at most $2j\le
\alpha N$ and boundary contained in $J$, contradicting~\eqref{eq:expand}.
A small kernel support belongs to this union. The marked unit remains
inconsistent since $\im M_J\subseteq\im M$.
\end{proof}

\section{A common obstruction to clause exchange}\label{sec:lower}

Consider a nonempty fixed number of disjoint doubled carriers with
matrices $M_J$ as above. Each has an admissible charge fixed independently of the symbols. The
deletions, charges and primes may differ across carriers. All carrier primes are fixed independently of $n$.

\begin{proposition}[Missing characteristics]\label{prop:lower}
Assume the conjunction is unsatisfiable. If none of the carrier primes
belongs to $S$, every flat refutation of
the conjunction costs $2^{\Omega(n)}$. The same holds for hybrids and
native refutations, uniformly over all allowed deletions and charges.
\end{proposition}

In the applications each retained carrier has a marked unit charge
outside $D(J)$. Such a carrier is inconsistent even after doubling,
since the differences $z^+-z^-$ range over $\F_p^{n-j}$ and
the unit lies outside $\im M_J$.

The proof has two steps. First we construct a test of low-support
functions that is stable under PCR multiplication within a cutoff.
On a local Boolean clause the test gives the same answer in every
verifying field. Then one restriction of the entire transcript puts
all uses of this test below the cutoff.

\subsection{A quotient for one copy of each symbol}
Start with one undoubled system $M_Jz=b$ over $\F_p$ and a verifying
field of characteristic different from $p$. Extend the verifying field
to a field $K$ containing a primitive $p$th root of unity $\omega$.
Such an extension exists since $X^p-1$ is separable. All original
derivations remain valid over $K$. On the full symbol space the
characters
\[
 \chi_\gamma(z)=\omega^{\gamma\cdot z},\qquad
 \gamma\in\F_p^{n-j},
\]
form a basis for $K$-valued functions by orthogonality, since $p$ is
invertible in $K$. Let $R_t$ be the span of characters with $\wt\gamma
\le t$. Every function depending on at most $t$ symbols is in $R_t$.
A sum of such functions can depend on many more symbols. Products
satisfy $R_iR_j\subseteq R_{i+j}$ since character multiplication adds
frequencies and the support of the sum lies in the union of the supports.

For frequencies of weight at most $d$ identify $\gamma$ and $\eta$ when
\begin{equation}\label{eq:equiv}
 \gamma-\eta=M_J^Th,\qquad \wt h\le L.
\end{equation}
By~\eqref{eq:weight} such a witness has weight at most $2d+j\le3d$.
Negation gives symmetry and addition gives transitivity since
$6d\le L$. Any two witnesses differ by a small kernel vector, so
$\omega^{h\cdot b}$ is well defined by admissibility. These ratios
multiply along chains. For each class $E$ fix a representative $\eta_E$
and a separate basis vector $u_E$. Define the linear map
\begin{equation}\label{eq:quot}
 \pi:R_d\longrightarrow\bigoplus_E K u_E,\qquad
 \pi(\chi_\gamma)=\omega^{h\cdot b}u_E
 \quad\text{when }\gamma-\eta_E=M_J^Th,\quad\wt h\le L.
\end{equation}

\begin{lemma}[Multiplication and local zeros]\label{lem:affine}
The constant $1$ has nonzero image. If $a\in R_{d-1}\cap\ker\pi$
and $t$ depends on one symbol, then $ta\in R_d\cap\ker\pi$.
For every set $Q$ of at most $d$ symbols there is a nonempty affine
set $A_Q\subseteq\F_p^Q$, independent of $K$, such that for all
functions $a$ on $Q$,
\begin{equation}\label{eq:affine}
 \pi(a)=0\quad\Longleftrightarrow\quad a|_{A_Q}=0.
\end{equation}
Every row supported in $Q$ holds throughout $A_Q$.
\end{lemma}
\begin{proof}
A character always has nonzero image. In weight at most $d-1$ the
kernel is spanned by differences
$\chi_\gamma-\omega^{h\cdot b}\chi_\eta$ for pairs in~\eqref{eq:equiv}
with both weights at most $d-1$. Indeed, within each class compare
to any one of its frequencies in that smaller range. Translation of
both frequencies by a common frequency of weight at most one preserves
their witness and puts both weights at most $d$. Expand $t$ in
one-symbol characters to conclude.

For the local statement put
\[
 W_Q=\{(M_J^Th)|_Q:\ \wt h\le L,\ 
                   \supp(M_J^Th)\subseteq Q\}.
\]
By~\eqref{eq:weight} each witness here has weight at most $d+j\le2d$.
Any two can be added within the cutoff, and scalar multiplication
cannot enlarge a support. Hence $W_Q$ is a subspace and
$\ell((M_J^Th)|_Q)=h\cdot b$ is a well-defined linear functional
by admissibility. Set
\[
 A_Q=\{z_Q:\ w\cdot z_Q=\ell(w)\ \text{for all }w\in W_Q\}.
\]
Extending $\ell$ to the full dual pairing gives a point $z_0$ and
$A_Q=z_0+W_Q^\perp$. Single-row witnesses give the asserted equations.
For frequencies supported in $Q$, equivalence means that their
difference lies in $W_Q$. On $A_Q$ the corresponding characters have
exactly the ratio in~\eqref{eq:quot}. Choose one frequency supported in $Q$ from each class meeting this scope. These representatives restrict to linearly independent functions, by translating to
$W_Q^\perp$ and using character orthogonality there. This proves
\eqref{eq:affine}.
\end{proof}

\hl{Several carriers and changes of field}
Fix one verifying characteristic. Take an extension $K$ containing roots
$\omega_i$ for all carrier primes $p_i$ and restrict $\bigotimes_i\pi_i$
to character products of \emph{total} weight at most $d$. Write $R_t,\pi$
for the corresponding spaces and map. Products with distinct tuples
of classes map to multiples of distinct basis vectors. Within one tuple
the kernel is spanned by pair differences with ratio
\[
 \prod_i\omega_i^{h_i\cdot b_i},\qquad
 \gamma_i-\eta_i=M_{J_i}^T h_i,\quad \wt h_i\le L,
\]
where $b_i$ denotes the whole charge of carrier $i$. Comparing only
products of total weight at most $d-1$, a common shift in one symbol
preserves all these witnesses and the ratio. Both products now have
total weight at most $d$. This proves the multiplication assertion
for the product even when some primes coincide.

If a scope $Q$ of size at most $d$ splits into $Q_i$ in the factors,
all products of characters supported in those $Q_i$ are within the
total cutoff. Independence of the restricted character families in
Lemma~\ref{lem:affine} gives independence of their tensor products.
Consequently~\eqref{eq:affine} holds on $\prod_i A_{Q_i}$. This product
of sets is the same for every verifying characteristic. For a Boolean
falsity indicator on $Q$ the assertion of zero image therefore passes
from one field to another. This comparison only concerns Boolean zero sets.

For instance, if two rows read $z_1+z_2=b_1$ and $z_2+z_3=b_2$,
their difference is a witness on $Q=\{1,3\}$. Any pair $(a,c)$ with
$a-c\ne b_1-b_2$ in $\F_p$ is excluded on $A_Q$. Hence the monomial
$x_{z_1,a}x_{z_3,c}$ has zero image in every verifying field, even
though the two underlying row polynomials use the arithmetic of $\F_p$.

\subsection{Restricting a transcript and guarding its certificates}
\begin{proof}[Proof of Proposition~\ref{prop:lower}]
Let $P$ be the largest carrier prime and $H=\lfloor(d-1)/2\rfloor$.
In every undeleted column choose one of its two copies uniformly at
random and fix that entire symbol to a uniform value of its field.
Make these choices independently over all columns and systems.
If the negative copy remains free, reindex its values by negation.
We now have one symbol per surviving column, with right-hand side
shifted by an element of $\im M_J$. Thus admissibility persists.

For a flat proof of cost $s$ inspect every monomial occurrence in
every certificate and also the falsity monomial of every message.
There are at most $2s$ occurrences to inspect. For a monomial
touching $r$ distinct column pairs choose one formal factor on each.
The probability of setting that factor to zero is at least $1/(2P)$:
we must choose its copy and then kill an indicator or its complement.
These tests are independent across pairs. The survival probability
is at most $\exp(-r/(2P))$. If
\begin{equation}\label{eq:prune}
 2s\exp(-H/(2P))<1,
\end{equation}
some restriction kills every inspected monomial touching more than $H$
pairs. Restrict the proof as in Lemma~\ref{lem:support}, ending it at
the first message that becomes empty if necessary. Substitution can
merge or cancel terms but cannot introduce a wider term.

Interpret each remaining line as a function on the full symbol space:
$x_{z,a}$ is $\ind\{z=a\}$ and its twin is $1-\ind\{z=a\}$. Each term lies in $R_H$, so the line does too. Each surviving
message monomial is a function on a \emph{single scope} of at most $H$
symbols. This last assertion needs the separate inspection of messages.
The one-hot and Boolean axioms vanish identically. Each restricted input
row clause vanishes on the local affine set by Lemma~\ref{lem:affine},
since its scope contains the row's support and is bounded independently
of $n$. Thus all input lines have zero image for large $n$.

Proceed through the messages in order. Suppose earlier message
monomials have zero image over every available verifying field, using
the respective extensions. For the current certificate work in its
field and set $m=P_C$, or $m=1$ at the final contradiction. For each
line $a$ of the certificate we claim
\[
                    ma\in R_{2H}\cap\ker\pi.
\]
For an input or an earlier message, multiply by the factors of $m$ in
sequence. Each partial product with the premise belongs to $R_{2H}$
because the prefix uses at most $H$ symbols and the premise belongs to
$R_H$. Since $2H\le d-1$, each multiplication is justified. Falsifying
units vanish after multiplication by $m$ because the opposite indicator
occurs in $m$. Linear combinations preserve the assertion. In a PCR
multiplication apply the one-symbol rule to the preceding guarded line.
This initially gives membership in $R_d\cap\ker\pi$. The
new unguarded line belongs to $R_H$ by the restriction of the entire
transcript. Multiplying it by $m\in R_H$ places its guarded version
back in $R_{2H}$. This explains the slack of one in the cutoff.

The certificate ends in $1$, so $\pi(m)=0$. The local test transfers this
conclusion about $m$ to every verifying field, proving the induction
step. At the final contradiction it would give $\pi(1)=0$, which is
impossible. Thus~\eqref{eq:prune} fails, giving
$s\ge\frac12\exp(H/(2P))$. A native proof incurs just one extra unit for the terminal clause.
The polynomial simulation of Lemma~\ref{lem:sim} gives the hybrid lower bound because
the formulas have linearly many literal occurrences and polynomial
encoding length.
\end{proof}

\section{Making different fields responsible for different vertices}
\label{sec:modules}

\begin{lemma}[Flow graph]\label{lem:graph}
For all sufficiently large $n$ there is a loopless multigraph $G$ on
$n$ vertices of maximum degree at most $32$ for which every vertex set
$U$ of size at most $n/2$ has at least $4|U|$ edges to its complement,
counting multiplicities.
\end{lemma}
\begin{proof}
Use the directed edges $v\to\tau(v)$ of sixteen independent uniform
permutations. Drop loops and retain parallel edges, forgetting directions
for the cut count. A $k$-set with fewer than $4k$ crossing edges has
fewer than $2k$ outgoing edges since each permutation balances the two
directions. At least $14k$ of the $16k$ images lie inside the set.
For any specified $14k$ positions the probability is at most
$(k/n)^{14k}$ by sampling without replacement in each permutation.
Thus the probability of some bad $k$-set is at most
\[
 \binom nk\binom{16k}{2k}(k/n)^{14k}
 \le [e(8e)^2(k/n)^{13}]^k.
\]
The bracket is less than $1/4$ for $k\le n/2$, so the sum is less
than one. The degree bound follows from the construction.
\end{proof}

Orient the edges of such a graph in any way. Let $B$ be its signed
incidence matrix, with $+1$ at the head of an edge and $-1$ at the
tail. A system $BX=c$ on any subgraph is solvable precisely when
each connected component has total charge zero. Necessity follows by
summing rows, and sufficiency follows by setting non-tree edges to zero
and solving from the leaves of a spanning tree in each component.
This also works in characteristic two.

\subsection{A block for a nonempty set of primes}
Fix a nonempty finite set $A$ of primes and $q\in A$, independently of $n$. Partition the $n$
vertices into sets $V_p$, $p\in A$, as evenly as possible, and fix
a vertex $r$. For a Boolean parameter $\sigma$ or a fixed value of
that parameter, use one-hot edge symbols $X$ over $\F_q$. The intended
flow equation is $BX=\sigma e_r$. Define the violation at $v$ by
\begin{equation}\label{eq:delta}
 \delta_v(X,\sigma)=\ind\{(BX)_v\ne\sigma\ind\{v=r\}\}.
\end{equation}
This is a Boolean table computed using $\F_q$. Its entries may be read
as zero and one in any field.

For each $p\in A$ take a separate doubled carrier over $\F_p$. Assign
the vertices of $V_p$ injectively to marked rows by $v\mapsto i_p(v)$.
The block $U_A(\sigma)$ consists of the one-hot clauses and the local
row clauses for
\begin{equation}\label{eq:block}
 M(z_p^+-z_p^-)=\sum_{v\in V_p} e_{i_p(v)}\delta_v(X,\sigma),
                      \qquad p\in A .
\end{equation}
The flow equations themselves are absent. Each marked row is encoded
directly on its carrier symbols and the incident edge symbols, with
$\sigma$ needed only at the root. In particular there is no separate
input that reports a violation. In $U_A(0)$ and $U_A(1)$ the parameter
is substituted as a constant before encoding. In $U_A(\sigma)$ with a
free tag the root relation uses one more input bit.

The size is $\Theta(n)$ for fixed $A$. A row uses at most sixteen
carrier symbols, at most $32$ edge symbols and at most one parameter.
Each carrier symbol participates in at most sixteen rows, each edge
symbol in two and the parameter in at most one. Expanding these fixed
tables into clauses preserves bounded width and bounded occurrence,
although the constants can be large.

\begin{lemma}[Activation and exchange]\label{lem:block}
The block $U_A(0)$ is satisfiable and $U_A(1)$ is unsatisfiable.
If $A\subseteq S$, the active block has a flat proof with one simultaneous
batch, constant degree, $O(n)$ message volume and cost
$O(n^2\log(2+n))$. For $A=\{p\}$ the proof can be native, also when
activation is supplied by the unit $\sigma=1$.
\end{lemma}
\begin{proof}
Use zero edge values and equal carrier copies at zero activation. At
unit activation~\eqref{eq:dual} forces each $\delta_v$ to vanish.
Summing the resulting flow equations gives $0=1$.

For each vertex and each tuple of incident edge values violating its
equation, export the clause excluding that tuple. In the field $p$
assigned to the vertex, Lemma~\ref{lem:extract} gives $\delta_v=0$.
The units falsifying the proposed clause fix the selected indicators to
one. With the one-hot clauses these units imply $\delta_v=1$ by a
bounded local calculation, closing the certificate. This does not use
any earlier export. There are $O(n)$ clauses of constant width. Even
repeating the row calculations for each certificate costs in total
$O(n^2\log(2+n))$. In $\F_q$ the exported clauses give the ordinary
linear flow rows by local calculations. Sum them by balanced additions
to finish.

For a singleton, $p=q$. Use the derived lines $\delta_v=0$ directly
with the one-hot clauses to infer the linear flow rows in the same
proof. If $\sigma$ is a bit, include its activation unit in the root
calculation. All local derivations have bounded degree and the sums
preserve that bound.
\end{proof}

\hl{A two-vertex illustration}
For the exchange step alone, use a single edge with value $X\in\F_2$,
oriented toward the root. Assign the root to method $2$ and the other
vertex to method $3$. Give each the two-row carrier
$z^+-z^-=\delta_v$, $z^+-z^-=0$ in its own field.
The root excludes $X=0$ and the other vertex excludes $X=1$.
The simultaneous messages are $\neg x_{X,0}$ and $\neg x_{X,1}$,
which contradict the at-least-one clause. This tiny example illustrates
the certificates only. The lower bounds use the expanding graphs.

\begin{lemma}[Leaving a single violation]\label{lem:defect}
For any $p\in A$ and $v\in V_p$, $U_A(1)$ has a restriction to just
the doubled carrier over $\F_p$ with charge $e_{i_p(v)}$.
\end{lemma}
\begin{proof}
The graph is connected by Lemma~\ref{lem:graph}. Solve
$BX=e_r-e_v$ and fix all edge symbols accordingly. Only $v$ violates
its intended equation, also when $v=r$. Set the two copies equal in
every carrier other than the one for $p$. Their clauses disappear,
and the remaining row relations have the stated charge.
\end{proof}

Lemma~\ref{lem:defect} immediately handles an unavailable prime.
The harder situation for a case tree is that all primes in $A$ may be
available. The location of the violation must then remain undecided
until the tree has selected its leaf field.

\section{Why a decision tree cannot choose the field cheaply}
\label{sec:case}

\begin{proposition}[Adaptive case lower bound]\label{prop:case}
Let $F$ be a conjunction of a fixed positive number of variable-disjoint
blocks $U_A(1)$, with each $A$ fixed independently of $n$. Suppose
that for every block and every $h\in S$ there
is a $p\in A$ with $p\ne h$. Then $\Cse(F;S)\ge 2^{\Omega(n)}$.
\end{proposition}
\begin{proof}
Follow one path in an arbitrary case tree. In addition to answering
queries we keep private assignments of entire symbols, only to constrain
our later answers. A \emph{counted step} will be one at which both
answers are possible and we choose a child with at most half the leaves
of the current subtree. Let $u$ count these steps across all blocks.

\hl{Carrier queries}
When either symbol of a column pair is first touched, choose the child
with fewer leaves, breaking ties arbitrarily. Assign the two copies the
same value consistent with this answer. Both answers to a single
indicator query are possible because the alphabet has at least two
elements. Count this step. All later answers on the pair are forced.
The pair contributes zero to the left side of~\eqref{eq:block}.

\hl{Flow queries}
In each graph maintain the unassigned edges and a residual charge,
initially $e_r$. When assigning an edge, delete it and subtract its
signed contribution from the residual charge. Repeated queries on
the same symbol use its assigned value. If a newly touched edge is
not a bridge in the remaining graph, take the smaller child by leaf
count and choose a full edge value consistent with that answer. Count
the step. The component totals do not change.

If deletion divides a component into two, choose the edge value making
the smaller piece by vertex count have total charge zero, with ties
broken arbitrarily. This value exists uniquely since the coefficient
in its cut is $1$ or $-1$. Take the corresponding child without counting
the step. The larger piece inherits the old total. These rules apply
to every query without fixing a leaf field in advance.

\hl{The remaining component}
Let $k$ be the largest block cardinality $|A|$. Fix
$0<\varepsilon<\min\{\alpha/16,1/(4k)\}$.
If $u\ge\varepsilon n$, the original tree has at least $2^u$ leaves
by the successive halvings. Otherwise, in each graph at every prefix
of this path let $t$ be the number of nonbridge deletions and $b'$ the
number of bridge deletions. We have $t\le u$ and there are $b'+1$
components. If all have at most $n/2$ vertices, summing their original
edge boundaries gives
\[
 4n\le 2(t+b'),
\]
impossible since $t\le u<\varepsilon n<n$ and $b'\le n-1$. Thus a component $W$ has more than
half the vertices. Summing instead over the other components, with
$m=n-|W|$, gives
\[
 4m\le 2(t+b'),\qquad b'\le m,\qquad m\le t.
\]
By the bridge rule the majority component retains total charge one,
and all others have total zero. Indeed, whenever the majority component
splits, its larger piece must be the new majority.

\hl{After the field is known}
At the selected leaf let $h$ be its verifying prime. Independently in
each block choose $p\in A\setminus\{h\}$. Let $J$ be the touched
columns of this carrier. We have $j\le u\le d$ for large $n$. Of the
vertices of $V_p$, at most $u$ are outside $W$ and at most $u$ have
their assigned row in $D(J)$ by Lemma~\ref{lem:deletion}. Since
$\lfloor n/|A|\rfloor>2u$, choose a vertex $v$ avoiding both losses.

Subtract $e_v$ from the residual charge and solve on the remaining
edges. The component totals now vanish. The completion respects every
answer and violates just the original flow row at $v$. Finish the
other carriers with equal copies, respecting the private assignments.
In the carrier for $p$ retain \emph{both} copies of every untouched
column. The residual formula of this block is the doubled carrier
with matrix $M_J$ and admissible charge $e_{i_p(v)}$. A fixed pair
contributes zero and fixing complete symbols gives the residual
forbidden-tuple clauses exactly.

This is a further restriction of the leaf input. It leaves a product
of carriers whose primes all differ from $h$. By
Proposition~\ref{prop:lower} with the singleton verifying set $\{h\}$,
the restricted native proof costs $2^{\Omega(n)}$. Restriction cannot
increase that cost. Thus either the tree or a leaf proof is exponentially
large.
\end{proof}

\section{Realizing the two laws}\label{sec:assembly}

A selector allows a choice of field after reading a small
part of the input. For a nonempty $T\subseteq\Primes$ take fresh tag
bits $\sigma_p$, $p\in T$, and form
\begin{equation}\label{eq:tag}
 D_T=\operatorname{ExactlyOne}((\sigma_p)_{p\in T})
            \ \wedge\ \bigwedge_{p\in T} U_{\{p\}}(\sigma_p).
\end{equation}
ExactlyOne uses the one-hot clauses. Each tag enters just one carrier
row in addition to these clauses. Separate blocks always use disjoint
variables.

\begin{lemma}[Selector]\label{lem:tag}
The block $D_T$ is unsatisfiable. For $T\subseteq S$ it has short
pure case and one-batch exchange proofs with the bounds of
Theorem~\ref{thm:main}. For any $p\in T$ it restricts to $U_{\{p\}}(1)$.
\end{lemma}
\begin{proof}
Query all the tags. An illegal assignment falsifies a clause, and a
legal one activates a singleton block, refutable in its own field by
Lemma~\ref{lem:block}. The number of branches depends only on $T$.
For exchange, simultaneously certify all units $\neg\sigma_p$ in
their respective fields by the same lemma under the activation unit.
The tag clauses and these messages give a constant-size contradiction.
To restrict to a specified block, activate just that tag and satisfy
all inactive blocks by zero values.
\end{proof}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:main}]
First assume $f$ is nonzero. Set
\[
 \cA=\{A\in\Bmin(f):g(A)=0\},\qquad \cT=\Bmin(g).
\]
Every $A\in\cA$ has size at least two by singleton agreement. Use
\begin{equation}\label{eq:family}
 F_n=\bigwedge_{A\in\cA} U_A(1)\ \wedge\
                     \bigwedge_{T\in\cT} D_T .
\end{equation}
An empty conjunction contributes no clauses. A set $S$ is true for $f$
exactly when it contains a member of $\cA$ or $\cT$. Indeed, a minimal
true $f$-set left out of $\cA$ already contains a minimal true $g$-set,
and $g\le f$. Thus there is at least one block. The construction has
the asserted size and incidence bounds because all index sets are fixed.

\hl{Upper bounds}
If $f(S)=1$, refute any one of the indicated blocks by
Lemma~\ref{lem:block} or~\ref{lem:tag}. If $g(S)=1$, use a contained
$T$ and its tag queries. If $i_f(S)=1$, some such $T$ is a singleton
$\{p\}$. Its tag is a positive unit, so the singleton native proof
applies without a query. All these proofs ignore unrelated premises.

\hl{Exchange failures}
If $f(S)=0$, choose one missing prime from each $A$ and each $T$.
In each selector restrict to its chosen singleton, then use
Lemma~\ref{lem:defect} there and in each cooperative block with the
chosen prime. The remaining doubled carriers have no deleted columns,
so each marked unit is admissible by Lemma~\ref{lem:deletion}.
All their primes are absent from $S$. Proposition~\ref{prop:lower}
and restriction give the flat and hybrid lower bounds. If $i_f(S)=0$,
apply this argument separately to each singleton in $S$. The minimum
of finitely many uniform exponential lower bounds is still exponential.

\hl{Case failures}
If $g(S)=0$, each selector can be restricted to an active singleton
whose prime is missing from $S$. Leave the other blocks intact.
Every remaining block either has an absent singleton prime or has
at least two primes. Proposition~\ref{prop:case} applies, giving an
exponential case lower bound. In this argument the flow in a cooperative
block is completed only after a leaf is reached.

\hl{Endpoints and support}
If $f\equiv0$ then $g\equiv0$. Choose a fixed prime $p$ outside
$\Primes$ and use $U_{\{p\}}(1)$. Lemma~\ref{lem:defect} and
Proposition~\ref{prop:lower} give the same negative bounds. This
auxiliary prime does not enlarge the available list of methods.
Any finitely many small indices can be filled with a fixed contradiction.

For $g(S)=0$, the exponential case lower bound and the linear number
of variables give the path assertion by Corollary~\ref{cor:path}.
A polynomial-cost proof then needs a linear matching on a single path.
In fact~\eqref{eq:support} gives $\max_P v_P\ge cn-\log_2 s$ when
$\Cse(F_n;S)\ge 2^{cn}$. If also $f(S)=1$, the one-batch proof with
$O(n)$ literal occurrences simultaneously attains the matching, clause
count and bit count bounds up to constant factors. All constants can be
chosen uniformly over the finitely many nonempty $S$.
\end{proof}

\begin{corollary}[Arbitrary minimal bases]\label{cor:bases}
For any antichain of nonempty subsets of $\Primes$ there is a family
having precisely this antichain as its minimal exchange bases.
It can be chosen so every feasible set containing no feasible singleton
requires genuine cooperation.
\end{corollary}
\begin{proof}
Take $f$ to be the upward closure of the antichain and $g=i_f$.
These laws satisfy~\eqref{eq:laws}.
\end{proof}

On the realizing family the minimum number of nonfinal batches for
polynomial flat proofs is zero when $i_f(S)=1$, one when
$i_f(S)=0<f(S)$, and no number suffices when $f(S)=0$.
This batch count alone does not detect genuine cooperation.
In Example~\ref{ex:three} the formula is
\[
 U_{\{2,3\}}(1)\ \wedge\ U_{\{2,5\}}(1)\ \wedge\
 U_{\{3,5\}}(1)\ \wedge\ D_{\{2,3,5\}} .
\]
For instance, methods $2,3$ can refute the first block by exchange.
To see why a short case tree fails, activate only the tag for $5$ in
the selector and satisfy its inactive blocks. Follow the path chosen
in Proposition~\ref{prop:case}. If $u\ge\varepsilon n$, the tree
is already exponentially large. Otherwise the selected leaf still
allows us to choose the defect in each of the four blocks. The table
lists one possible choice of carrier prime per block.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Selected leaf field & $U_{\{2,3\}}$ & $U_{\{2,5\}}$ &
 $U_{\{3,5\}}$ & Activated singleton \\
\midrule
$\F_2$ & $3$ & $5$ & $3$ & $5$ \\
$\F_3$ & $2$ & $2$ & $5$ & $5$ \\
\bottomrule
\end{tabular}
\end{center}
Each row avoids the characteristic chosen at that leaf. With all
three methods one simply queries the tags. Every pair and the full
set have the same minimum batch count. Only the full set can replace
that batch by a short case tree.

\hl{Scope}
The classification concerns general CNFs and fixed lists of prime-field
PCR methods. The size bound permits constants depending on the alphabets
and the antichains. The path bound measures incidences between certified clauses and original
bits. It allows an arbitrary number of batches and arbitrary clause
width. It does not address general communication protocols, fresh
extension variables, polynomial messages or a growing list of fields.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\Needspace{9\baselineskip}
\begingroup\small\linespread{0.97}\selectfont
\phantomsection
\endgroup
\end{document}